\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{RGB}{17,51,77}
\definecolor{link}{RGB}{0,92,109}
\usepackage[colorlinks,linkcolor=link,urlcolor=link,citecolor=link,pdfauthor={Will Strinz},pdftitle={Conditional scalar bounds from four doublets in the three-dimensional O(2) bootstrap}]{hyperref}
\ifdefined\XeTeXversion
\DeclareFontShape{TU}{lmtt}{m}{n}{<->"[lmmono10-regular]"}{}
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\N}{\mu_N}
\newcommand{\T}{\mu_T}

\newcommand{\slot}{[L,U]\cup[3,\infty)}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Conditional scalar bounds from four doublets\\[4pt]
in the three-dimensional O(2) bootstrap\par}
\vspace{11pt}
{\large\href{https://orcid.org/0009-0007-7682-8284}{Will Strinz}}\\[4pt]
{\small ORCID 0009-0007-7682-8284 \(\,\cdot\,\) December 2026}
\end{center}
\begin{abstract}
Consider a real charge-one doublet in a reflection-positive three-dimensional \(O(2)\) crossing system. For \(1/2\le\Delta_\phi\le0.519110\), assume that at most one nonidentity neutral scalar dimension contributes below \(2.99994\). If all coupled charge-two scalars have dimension at least \(1.236179994\), the neutral dimension exists and lies strictly between \(1.51032002\) and \(1.519985\). The same conclusion holds in place of the charged gap if the first moment of ordinary squared charged scalar couplings about \(1.23618\), through dimension \(7/4\), is nonnegative. We give versions with arbitrary neutral multiplicity and additional moment tests on a narrower external interval. The results exclude a closed interval motivated by helium calorimetry under explicit spectral and thermal assumptions. The proof uses exact polynomial signs and rigorous radial tail bounds. A positive solution in the degree-37 projection illustrates a limitation for enlarged neutral support.
\end{abstract}

\sect{Question and relation to earlier bounds}
The zero-gravity measurement of Lipa et al.~\cite{lipa} reports a specific-heat exponent \(\alpha=-0.0127\pm0.0003\). We take three times the quoted uncertainty on either side as a fixed comparison interval, with no distributional interpretation. Under the thermal dictionary of Section~\ref{thermal}, the corresponding neutral dimensions run from
\[
             L=\frac{5059}{3353}\qquad\text{to}\qquad U=\frac{1267}{839}.
\]
What charged information is sufficient to exclude this entire interval using only the four-point function of a single doublet?

Chester et al.~\cite{chester} studied a mixed system with external \(\phi,s,t\) and constrained the common three-point coefficients. Their numerical estimates for \(\Delta_\phi\) and \(\Delta_t\), Eqs.~(40)--(42), motivate the comparison windows
\[
     [0.519066,0.519110]\,,\qquad [1.23618,1.23640].
\]
We treat these endpoints as chosen hypotheses wherever used. Their estimate of \(\Delta_s\) plays no role in the proof.

Our earlier private calculation~\cite{mixed} treated 22 mixed equations, both windows and a shared isolated OPE vector. The argument here works on three equations. It drops the upper charged endpoint, charged isolation and the separate charge-one, three and four scalar gaps. It also gives a quantitative test for charged weight below the old floor. No mixed-system certificate is required for the results below.
\newpage
\sect{Common hypotheses and baseline exclusions}\label{main}
Fix a real charge-one scalar doublet \(\phi\) of dimension \(p\) in three dimensions. Assume unit identity coefficient, the identical-doublet crossing equations of Section~\ref{normal}, and positive primary measures with physical conformal blocks. Spins in the symmetric neutral, antisymmetric neutral and traceless charge-two representations \(N,A,T\) are respectively even, odd and even. Assume \(d\ge1/2\) for scalars and \(d\ge\ell+1\) for spin \(\ell>0\). Use the physical quotient at shortening. Assume reflection positivity of the state expansions and convergence of the positive reflected radial sum at some radius strictly above \(3-2\sqrt2\). These are common hypotheses throughout.

Write \(\N,\T\) for the two scalar measures, with the identity removed. They count squared operator product expansion (OPE) coefficients in the convention of Section~\ref{normal}. A dimension contributes only through nonzero weight. Degenerate primaries add at the same dimension. The phrase \emph{at most one} means that the restriction of the measure to the indicated range is zero or concentrated at one dimension. This allows degeneracy. The restriction is to the half-open interval itself. A limit point at the threshold need not carry an atom there. An operator with zero coupling is invisible to this measure and can occur at any allowed dimension. The mass statements allow continuous measures. All finite decimals denote exact rationals. Put
\[
  G=1.23618,\quad B=1.23613,\quad P=0.519110,\quad P_-=0.519066,\quad H_*=1.519985 .
\]

\begin{theorem}[I. Wider doublet window]\label{wide}
Suppose \(1/2\le p\le0.519128\) and \(\T([1/2,G))=0\).
If \(\N([1/2,0.51))=0\), then \(\N((U,3))>0\).
Alternatively, if at most one neutral scalar dimension contributes below three, it exists and satisfies \(U<s<H_*\).
\end{theorem}

\begin{theorem}[II. One-sided improvement]\label{focus}
Suppose \(1/2\le p\le P\) and \(\T([1/2,G))=0\).
If \(\N([1/2,1))=0\), then \(\N((1.51032,3))>0\).
Alternatively, if at most one neutral scalar dimension contributes below three, it exists and satisfies \(1.51032<s<H_*\).
\end{theorem}

For the next result put \(\dd\nu_T(d)=g_{d,0}(1/2,1/2)\,\dd\T(d)\), where \(g\) has the leading normalization in Eq.~\eqref{radial}. Here \(\nu_T\) is unnormalized. This weight includes descendants at their primary's dimension in the integral. Define \(I_o=(1/2,5/2]\), \(I_c=(1/2,3)\).

\begin{theorem}[III. Charged means]\label{means}
Let \(P_-\le p\le P\) and let \(\N\) be concentrated on \(\slot\). Impose only unitarity on charged dimensions. Then \(\T((1/2,B))>0\) and
\begin{equation}\label{meansineq}
 \int_{I_o}(d-1.23612999971)\,\dd\T(d)<0,\qquad
 \int_{I_c}(d-1.23612999960)\,\dd\nu_T(d)<0 .
\end{equation}
\end{theorem}

\noindent
Either reversed weak inequality alone excludes this neutral support. A vanishing measure in the integration range gives zero, hence is excluded. Dividing by the corresponding positive mass gives the two mean bounds. No mean is assigned to a zero measure.

Theorems~\ref{new} and~\ref{comparison} below strengthen the one-sided conclusion of Theorem~\ref{focus}. They retain the distinction between a mass statement and a statement about a single contributing dimension.
\newpage
\sect{Scope and thermal interpretation}\label{thermal}
All three baseline regimes exclude the closed shuttle slot when the indicated charged condition holds and all neutral weight below three lies in \([L,U]\). Both endpoints and the absence of any such weight are included. In I and II the floor and the single-dimension condition are alternatives. In particular a claim that \emph{the lowest} neutral dimension exceeds \(U\) would not follow from the mass conclusion with arbitrary multiplicity. The larger \(p\) ceiling in I cannot be combined with the stronger endpoint in II on this evidence.

The ordinary condition in III allows, for example, equal squared weights at charged dimensions \(1.10\) and \(1.40\) and no other charged scalar through \(2.5\). Their ordinary mean is \(1.25\). This example tests the hypothesis alone. The block-weighted mean generally differs. Convergence at the central point and the positive leading term of the block ensure finiteness of both masses on these bounded intervals.

\subsection{Projection from the mixed system}
In the earlier mixed problem the scalar floors following the designated isolated exchanges in \(0^+,1,2^+,3,4\) were \(3,3,3,1,3\), respectively. The diagonal corresponding to \(\phi\phi\) of any positive matrix measure is nonnegative, including when the allowed vectors lie in a conserved subspace. In the shared isolated vector
\[
 (\lambda_{sss},\lambda_{\phi\phi s},\lambda_{tts},\lambda_{\phi\phi t})
                         =(x,y,z,w)
\]
only \(y^2,w^2\) occur in the projected neutral and charged scalar measures. This argument covers every scale and sign, including \(y=0\) or \(w=0\). If a putative thermal operator has zero \(\phi\phi\) coupling it cannot supply the required neutral mass. All old charged positions meet the floor in I and II and both weak lower-moment conditions in III. Thus the mixed exclusions follow by restriction. The converse extension of a projected solution to mixed data is not assumed.

\subsection{An additional physical identification}
Suppose a single contributing neutral dimension below three is identified with the thermal scalar, its renormalization group eigenvalue is \(3-s=1/\nu_{\rm crit}\), and hyperscaling holds. Then
\[
 \alpha=2-\frac{3}{3-s},\qquad
 s=3-\frac{3}{2-\alpha},\qquad
 \frac{\dd\alpha}{\dd s}=-\frac{3}{(3-s)^2}.
\]
Thus \(-0.0136\) maps to \(U\) and \(-0.0118\) to \(L\). Under II,
\[
 s>\frac{18879}{12500}=U+\frac{1981}{10487500}
 \quad\Longrightarrow\quad
 \nu_{\rm crit}>\frac{12500}{18621}
 \quad\Longrightarrow\quad
 \alpha<2-\frac{37500}{18621}=-\frac{86}{6207}.
\]
The identification and the spectral hypotheses must be assessed separately for a physical system. Crossing alone does not establish them for liquid helium.
\newpage
\sect{Crossing and the state expansion}\label{normal}
Let \(u=\delta_{ij}\delta_{kl}, v=\delta_{ik}\delta_{jl}, w=\delta_{il}\delta_{jk}\). In reflected order expand in the positive tensors \(2u,2(w-v),v+w-u\) for \(N,A,T\), with unit identity in \(N\). Thus the tensor coefficient of the identity before any common rescaling is \(2u\). Equivalently one can divide all three tensors by two. Scalar weights throughout refer to these block coefficients relative to the identity. A constant change in the charged tensor changes the absolute mass scale, but cancels from a charged mean. Crossing exchanges \(u,w\). If the three tensor coefficients are \(a,b,c\), use \((a+c,2b,c-a)/2\). Put
\[
 X=z+\bar z-1,\qquad Y=(z-\bar z)^2,\qquad
 {\cal F}_{d,\ell}=((1-X)^2-Y)^p g_{d,\ell}(z,\bar z).
\]
The prefactor is \([4(1-z)(1-\bar z)]^p\). Reflection takes \(X\) to \(-X\). In the three rows below, take the indicated ordinary Taylor coefficients \([X^iY^h]\) of \({\cal F}\), with the indicated multipliers, and sum against the primary measures. Each sum including identity vanishes.
\begin{center}
\begin{tabular}{ccrrr}
\toprule Row & parity of \(i\)& \(N\)& \(A\)& \(T\)\\\midrule
1 & odd & 1&1&0\\
2 & odd & 0&\(-2\)&1\\
3 & even & \(-1\)&1&1\\\bottomrule
\end{tabular}
\end{center}
For identity put \(g=1\). These are the first three mixed rows after division by two. An exactly short scalar at \(d=1/2\) has zero weight. With one external field at infinity its three-point function would require \(|x|^{-1/2}\) to be harmonic away from zero by the null equation. Its Laplacian is \(-|x|^{-5/2}/4\).

\subsection{From primaries to positive states}
Set \(x=\rho(z), y=\rho(\bar z)\), with \(\rho(z)=z/(1+\sqrt{1-z})^2\), \(r=\sqrt{xy}\), \(\theta=\tfrac12\log(x/y)\), and \(r_0=3-2\sqrt2\). In the equal-pair expansion~\cite{radial},
\begin{equation}\label{radial}
 g_{d,\ell}=(4r)^d\sum_{i\ge0}r^{2i}F_i(\theta),\qquad
 F_i=\sum_j b_{ij}P_j(\cosh\theta),\qquad F_0=P_\ell(\cosh\theta).
\end{equation}
Here \(P_j(1)=1\) for the Legendre polynomials. The \(b_{ij}\) are squared reflected amplitudes, hence nonnegative. Insert an orthonormal state basis between antipodal pairs and their radial reflections. At fixed energy and spin the sum over magnetic components gives the zonal kernel by the spherical harmonic addition theorem. Its positive diagonal normalization is absorbed in \(b_{ij}\). A level \(n\) descendant couples through the symmetric traceless spin tensor and \(n\) translations. Reversing the pair changes its two-scalar amplitude by \((-1)^{\ell+n}\) in the parity-even scalar three-point structure. Fixed exchange parity removes odd levels. Consequently \(j\equiv\ell\bmod 2\), and \(|j-\ell|\le2i\). This persists upon quotienting by null states.

For \(E=d+2i\), the generating function for \(P_j\) gives
\[
 r^E P_j(\cosh\theta)=4^{-j}\sum_{k=0}^j
 \binom{2k}{k}\binom{2j-2k}{j-k}x^{(E-j)/2+k}y^{(E+j)/2-k}.
\]
The coefficients sum to one and \(j\le E\). On a complex neighborhood of the center, a slightly larger diagonal radius thus gives a summable majorant. Cauchy estimates justify the finite derivatives and integration against positive measures. See also~\cite{ope}.
\newpage
\sect{Computing the physical blocks}
In the normalization of~\cite{casimir}, with the quadratic operator scaled to eigenvalue \(d(d-3)+\ell(\ell+1)\), the equal-pair operator reads
\[
 2\sum_{(z,w)=(z_1,z_2),(z_2,z_1)}
 \left(z^2(1-z)\partial_z^2-z^2\partial_z+
                   \frac{zw(1-z)}{z-w}\partial_z\right),\qquad (z_1,z_2)=(z,\bar z).
\]
Write \(V=\partial_\theta\), \(C=\cosh(2\theta)\), \(S=\sinh(2\theta)\), \(E_i=d+2i\), and
\[
 H_i=\big[E_i(E_i-3)-d(d-3)-\ell(\ell+1)+V^2+\coth(\theta)V\big]F_i .
\]
Substitute \(z=4x/(1+x)^2\), \(2x\partial_x=r\partial_r+V\) and the corresponding \(y\) formula with \(-V\). Multiplying by \((1-r^2)(1-2Cr^2+r^4)\) and equating powers gives, with negative indices zero,
\begin{align*}
 H_i={}&(1+2C)(H_{i-1}+2E_{i-1}F_{i-1}-H_{i-2}-4E_{i-2}F_{i-2})\\
 &+H_{i-3}+6E_{i-3}F_{i-3}+4SV(F_{i-1}-F_{i-2}).
\end{align*}
For \(q=\cosh\theta\), use \(1+2C=4q^2-1\) and \(4SVP_j=8j(q^2P_j-qP_{j-1})\), interpreting the last expression as zero for \(j=0\). The divisor on \(P_j\) at \(n=2i>0\) is
\[
             \lambda_{ij}=n(n+2d-3)+j(j+1)-\ell(\ell+1).
\]
If \(\ell\ge n\), the minimum at \(j=\ell-n\) is \(2n(d-\ell+n-2)>0\). For \(1\le\ell<n\), the bound \(n(n+2\ell-1)-\ell(\ell+1)>0\) follows by concavity in \(\ell\). For scalars only \(d=1/2,n=2,j=0\) can give zero. Thus the recurrence also fixes the physical spinning blocks at \(d=\ell+1\).

\subsection{Finite rational calculation}
For retained levels through \(2m\), use the trial denominator
\[
 R_m=\prod_{n=2,4,\ldots,2m}(n+d+\ell-1)(n+d-\ell-2)(n+2d-3).
\]
All factors are positive on the contributing domains. At step \(i\) use \(R_i\), clearing earlier levels to the same denominator. The verifier requires exact division with zero remainder for the resulting spin coefficients. Backward multiplication by \(R_m/R_i\) then gives one denominator for contraction. At the short scalar endpoint one checks a cleared polynomial limit only.

A witness consists of integer weights on \(X^iY^h\), \(i+2h\le D,\ h\le H\), ordered by \(h\), row, then \(i\). The prefactor has coefficients \((-1)^{i+h}\binom{p}{h}\binom{2p-2h}{i}\). Its polynomial dependence on \(p\) is converted to degree \(D\) Bernstein controls on the whole witness interval. The identity must have strictly positive action at every control. A nonnegative action on the remaining allowed blocks then contradicts crossing.
\newpage
\sect{From polynomial signs to all spins}\label{tails}
The series for \(\log(\rho((1+s)/2)/r_0)/\sqrt2\) has derivative \(1/((1+s)\sqrt{1-s})\). Its average and half difference at \(s=X\pm\sqrt Y\) give \(\log(r/r_0)/\sqrt2\) and \(\theta/\sqrt2\). For \(J=j(j+1)\) expand
\[
 P_j(1+w)=\sum_{b\ge0}w^b\prod_{k=0}^{b-1}\frac{J-k(k+1)}{2(k+1)^2},
 \qquad w=\cosh\theta-1 .
\]
After removing \((4r_0)^d\), a state has radial weight \((17-12\sqrt2)^i\). The remaining action at each external control is a polynomial in \(E,J\) over \(\mathbb Q(\sqrt2)\), of degree at most \(H\) in \(J\). This separates a state test from the primary recurrence.

\subsection{The infinite region}
For ordinary twist \(E\ge j+1\), take \(E=M+x,\ x\ge0\), and \(a\le J\le b=E(E-1)\) with \(a=0\) or \(2\) according to parity. For the monomial \(J^t\) the degree \(H\) Bernstein control of index \(k\) on this interval equals
\[
 \binom{H}{t}^{-1}\sum_{v=0}^t\binom{k}{v}\binom{H-k}{t-v}a^{t-v}b^v .
\]
Nonnegative power coefficients in \(x\) for all resulting controls suffice. Signs in the quadratic field reduce to integer comparisons of squares after checking signs of the two parts.

For \(E<M\) only integer \(j<M-1\) need be tested. At each such \(j\) the verifier proves the continuous energy test from a sufficient threshold \(C_j\in[j+1,M]\) to \(M\). In a given sector let \({\cal S}\) contain the exceptions \(C_j>j+1\). Since \(E\ge d+|j-\ell|\), the primary switch is
\[
 B_\ell=\max\big(\{\ell+1\}\cup\{C_j-|j-\ell|:j\in{\cal S}\}\big).
\]
Above this switch all ordinary levels pass. Below it the checker covers the allowed compact primary intervals and retains enough levels that every omitted ordinary state passes. In particular increasing \(\ell\) eventually leaves no compact test. No continuation from a finite sample of large spins is used.

\subsection{Compact intervals}
Use a nonnegative shifted dimension variable, e.g. \(d-\ell-1\) or \(d-1/2\) on the light scalar panel. A sign-aware dyadic enclosure of each radical coefficient gives a lower polynomial. On a rescaled panel \([0,1]\), the degree \(n\) controls of \(\sum_i a_ix^i\) are \(\sum_{i\le k}a_i \binom{k}{i}/\binom{n}{i}\). Their nonnegativity suffices by the partition of unity. Subdivision and endpoint tests use rationals. No sampled sign enters the conclusion.
\newpage
\sect{Light scalars and the external cover}\label{cover}
For \(1/2<d<1\) only the top state \(j=2i\) can violate ordinary twist. Its coefficient \(b_i=b_{i,2i}\) has \(b_0=1\) and
\[
 \frac{b_i}{b_{i-1}}=
 \frac{4(2i-1)^2(2i+d-2)}{(4i-3)(4i-1)(2i+d-1)} .
\]
Indeed only the previous highest spin can reach the new one, by the \(q^2P_j\) terms in the recurrence. The denominator exceeds the numerator by \(16(i-1)^2+14(i-1)+2+(1-d)\). Thus \(b_i\le1\) uniformly up to the pole.

Write \(W_{a,h}\) for the cleared weights of \(E^a[\theta^{2h}]P_j(\cosh\theta)\) at one external control, with an extra \(\sqrt2\) for odd \(a\). The angular coefficient is bounded by \(j^{2h}/(2h)!\) by the positive exponential expansion. With \(n=m+1\) the absolute omitted top-state action is bounded by
\[
 \frac{10}{9}\left(\frac3{100}\right)^n
 \sum_{a,h}|W_{a,h}|\,(1+(a\bmod 2))\,\frac{(2n+1)^{a+2h}}{(2h)!}.
\]
Here \(r_0^2<3/100\) and the checked inequality \(30(2n+3)^D<100(2n+1)^D\) makes the successive ratio less than \(1/10\). Subtracting this allowance from the constant weight pays it at least once since the retained diagonal sum starts at one. All lower spins in the omission satisfy the ordinary test.

\begin{table}[ht]
\centering\small
\begin{tabular}{llllr}
\toprule
Use & Closed \(p\) interval & Vector & \((D,H)\)& \(M\)\\\midrule
I, II & \([0.5,0.518]\)& Floor & \(21,9\)&96\\
I, II & \([0.518,0.519066]\)& Deep & \(25,9\)&128\\
I & \([0.519066,0.519110]\)& Weaker & \(35,17\)&176\\
I & \([0.519110,0.519120]\)& Slope & \(33,16\)&192\\
I & \([0.519120,0.519125]\)& Further & \(35,17\)&176\\
I & \([0.519125,0.519128]\)& Reach (outlook)& \(35,17\)&176\\
II & \([0.519066,0.519110]\)& Reach (focus)& \(35,17\)&176\\
I, II & \([0.5,0.519170]\)& Open19 & \(19,7\)&64\\\bottomrule
\end{tabular}
\caption{A sufficient selection of vectors. Open19 supplies the independent existence test. The two Reach entries are distinct.}\label{vectors}
\end{table}
\begin{proof}[Proof of I and II]
For \((F,A)=(0.51,U)\) or \((1,1.51032)\), respectively, each assigned mass vector in Table~\ref{vectors} covers \([F,A]\cup[3,\infty)\) in \(N\) and \([G,\infty)\) in \(T\) simultaneously. The tests above verify both pieces with one vector on each stratum, including singleton seams. Hence the floor forces mass in \((A,3)\). Independently Open19 excludes neutral support in \([1/2,1.0025]\cup[H_*,\infty)\) at the same charged floor. With at most one dimension below three this forces its existence above both floors. The mass bound then applies to that same dimension.
\end{proof}
\newpage
\sect{Two comparisons for the charged measure}\label{prices}
We now assume \(P_-\le p\le P\) and neutral support in \(\slot\). Use Weaker on this entire interval. It already has the required neutral and spinning signs. To remove the hard charged floor we need a signed lower bound on its scalar action. The two comparisons below use separate positive slopes.

\subsection{An absolute remainder from the diagonal}
Let \(f_i=F_i(0)\), \(S_m=\sum_{i=0}^m E_i f_i\). At \(\theta=0\) the recurrence reduces, in the formal variable \(t=r^2\), to
\((1-t)^3\sum_i H_i(0)t^i=6t(1-t)^2\sum_i E_i f_i t^i\).
Hence \(\sum_j\lambda_{ij}b_{ij}=6S_{i-1}\) for \(i>0\). Since \(\lambda_{ij}\ge n(n-2)\) at \(n=2i>2\) by the same angular minima as before,
\[
 f_i\le\frac{6S_{i-1}}{n(n-2)},\qquad
 S_i\le S_{i-1}\left(1+\frac{6E_i}{n(n-2)}\right).
\]
With \(n=2m+2,\ E=d+n\), the absolute tail in radial coordinate \(E_i^a[\theta^{2h}]\), after removing the primary factor, is bounded by
\begin{equation}\label{absolute}
 \frac87\,\frac{6S_m}{n(n-2)}
       \left(\frac3{100}\right)^{m+1}\frac{E^{a+2h}}{(2h)!}
\end{equation}
whenever \(\frac3{100}(1+6E/[n(n-2)])(1+2/E)^D<1/8\). This checked bound on the successive ratio decreases with level. The central case uses \(a=h=0\). For fixed columns, \(S_m\) is accumulated starting with \(S_0=d\). For a moving scalar \(1/2<d\le3\), put \(y=d-1/2\). Since \(\lambda_{1j}\ge4y\), we get \(yf_1\le3d/2\). Thus
\[
 yS_1\le yd+3d(d+2)/2\le30,\qquad
 yS_m\le M_m:=30\prod_{n=4,6,\dots,2m}\left(1+\frac{6(n+3)}{n(n-2)}\right).
\]
For \(d\ge1\) use \(S_m\le2M_m\). Near the pole apply Eq.~\eqref{absolute} after clearing \(R_m\), replacing \(R_mS_m\) by \((R_m/y)M_m\). This polynomial has nonnegative coefficients in \(y\). Bound \(E\) above by \(n+3\) in the numerator and below by \(n+1/2\) in the ratio test. These simultaneous bounds require no differentiability of the error in \(d\).

\subsection{Central weights}
At control \(i\) of the external Bernstein expansion, let \(I_i/m_N\) be the identity action and \(s_i/(2^{36}m_T)=\sigma_i>0\) the slope, in common units with sector clearing factors \(m_N,m_T>0\). The constant state in \(N\) supplies \(I_i\). The identity polynomial is also compared with direct contraction of the external prefactor at 36 rational points, enough for the degree-35 identity.

The \code{balance} comparison bounds the true charged action below by
\(\sigma_i(d-B)g_{d,0}(1/2,1/2)\) through three. On \(d\le B\), the multiplier is nonpositive, so a retained lower diagonal sum makes the test stronger. On \(B\le d\le3\), use an upper diagonal sum. The retained sum in leading units is at least one, and the absolute omitted sum there is below \(2^{-80}\), so inflation by \(1+2^{-80}\) suffices. In both cases use the lower action polynomial including the light correction where needed. After clearing the same denominators, multiplication by \(d-B\) and degree elevation give integer control inequalities. The slope on the two sides must agree for each \(i\).
\newpage
\subsection{Ordinary squared weights}
Write \(q_0=4r_0,\ \tau=1/q_0,\ x=d-B\). For the \code{plain} comparison use a new slope \(\sigma_i^{o}>0\). The reference polynomial after clearing denominators now represents just the leading term \(q_0^d\). The lower comparison is
\[
    \sigma_i^o q_0^d f x(1+3x/5).
\]
Here \(f=1\) below \(B\) and up through \(9/4\). On \([9/4,5/2]\) the certified fraction for Weaker is \(1122373194282213969/1152921504606846976\). In particular the last panel cannot simply be assigned fraction one.

For \(x<0\), \(1+3x/5\le1+x\log\tau\le\tau^x\), and multiplication by \(x\) reverses the inequality. For \(x\ge0\) we need \(f(1+3x/5)\tau^{-x}\ge1\). Its logarithm is concave on each panel. At the endpoints, bound \(\log\tau<0.378\) by the exponential series and use
\[
 e^y\le\sum_{k=0}^8\frac{y^k}{k!}+\frac{y^9}{9!(1-y/10)},\qquad y=0.378x.
\]
The rational comparisons hold at \(d=B,9/4\) for the first interval and at \(9/4,5/2\) for the last. This yields the lower bound \(\sigma_i^o q_0^B(d-B)\) throughout \(I_o\). Above this cutoff the original nonnegative charged sign suffices.

\subsection{Integrating the comparisons}
Write \(\dd\widetilde\mu_T=q_0^d\,\dd\T\) for the weights of columns divided by their leading radial normalization. They are distinct from both \(\dd\T\) and \(\dd\nu_T\). In particular the ordinary comparison uses \(q_0^d\tau^{d-B}=q_0^B\) before integration against \(\T\).

For the actual \(p\) take the nonnegative Bernstein combination of each set of lower bounds. Crossing sets the total to zero. Divide by the resulting positive slope. The identity divided by that slope is bounded below by the minimum of the control ratios, since a ratio of positive combinations is a weighted mean of ratios. Thus
\begin{align}
 \delta &\le \int_{I_c}(B-d)\,\dd\nu_T(d),
 &\delta&=\frac{1190839}{2000000000000000},\label{central}\\
 \delta_o &\le q_0^B\int_{I_o}(B-d)\,\dd\T(d),
 &\delta_o&=\min_i\frac{I_i}{m_N\sigma_i^{o}}>5.77\times10^{-10}.\label{plain}
\end{align}
The first constant is a certified lower bound for the analogous central ratio. Dropping a positive surplus at \(d=3\) weakens the central inequality. The ordinary coefficient in Eq.~\eqref{plain} is the rational entry \code{registered.mass[1]} of the joined comparison. All inequalities use the same Weaker input as the base sign proof. In particular the charged mass below \(B\) must be positive.
\newpage
\sect{Converting a deficit to a mean bound}
A positive deficit by itself does not give the stated numerical bounds on the means without an upper bound on the relevant mass. The constant and first derivative equations supply the needed scale.

\begin{proof}[Completion of the proof of III]
Let \(W_N,W_A,W_T\) be the central masses of \emph{all} states in each sector, now including identity and all spins. The constant even equation says \(W_N=W_A+W_T\). Divide the first \(X\) derivative by \(\sqrt2\). At the symmetric point it multiplies a state of energy \(E\) by \(E-c\), where \(c=\sqrt2p\). Denote these signed sums by \(D_N,D_A,D_T\). The odd rows give
\[
 D_N=-D_A,\qquad D_T=2D_A,\qquad
 D_N\ge (L-c)W_N-L .
\]
The last inequality uses \(E\ge L\) for every nonidentity neutral state and the identity contribution \(-c\). Also \(D_A\ge0\) by odd-spin unitarity. Therefore with \(c_0=1.414214P>c\),
\begin{equation}\label{mass}
 W_T\le W_N\le L/(L-c_0).
\end{equation}

Let \(m=\nu_T(I_c)\), \(\bar d=m^{-1}\int_{I_c} d\,\dd\nu_T(d)\). All descendants have energy at least their primary dimension, and charged states outside these scalar families have energy at least three. Thus \(D_T\ge m(\bar d-c)\). If \(\bar d\ge b_c=1.23612999960\), then \(D_N+D_T/2=0\) and \(W_N\ge m\) imply
\[
             m\big(L-c+(b_c-c)/2\big)\le L .
\]
But Eq.~\eqref{central} requires \(\delta\le m(B-\bar d)\), and the exact rational comparison
\[
              \delta\big(L-c_0+(b_c-c_0)/2\big)>L(B-b_c)
\]
contradicts this requirement.

For the ordinary mass \(m_o=\T(I_o)\) and its mean \(d_o\), Eq.~\eqref{plain} first gives \(d_o<B\). Since \(q_0^d\) is convex and decreasing, Jensen's inequality and the leading term of the charged block give
\[
     q_0^B m_o\le q_0^{d_o}m_o\le\int_{I_o}q_0^d\,\dd\T(d)\le W_T .
\]
Set \(b_o=1.23612999971\). The rational check
\(\delta_o(L-c_0)>L(B-b_o)\), together with Eqs.~\eqref{plain} and~\eqref{mass}, gives \(d_o<b_o\). Both divisions used positive finite masses by Section~\ref{prices}.
\end{proof}

The cutoff conventions matter here. In particular the coefficient multiplying \(\T\) in the central mean depends on the entire scalar block. Substituting the leading term for that block in a signed integral would require a new comparison on both sides of \(B\).
\newpage
\sect{Simultaneous relaxation of the scalar thresholds}\label{strong}
A closer check of the same degree-35 Focus functional permits four simultaneous changes. Put
\[
 G_*=1.236179994,\quad F_*=0.503065,\quad
 A_*=1.51032002,\quad h_*=2.99994.
\]
These endpoints were suggested in a computational review. We verified the enlarged continuous domains using the original integer vectors.

\begin{theorem}[Relaxed scalar support]\label{new}
Under the common hypotheses of Section~\ref{main}, let \(1/2\le p\le P\) and \(\T([1/2,G_*))=0\). If \(\N([1/2,F_*))=0\), then \(\N((A_*,h_*))>0\). Alternatively, if \(\N\) below \(h_*\) is concentrated on at most one dimension, it is nonzero there and that dimension satisfies \(A_*<s<H_*\).
\end{theorem}
\begin{proof}
In the last \(p\) interval of II we recomputed the identity, angular and discrete thresholds and the scalar tests of Reach. All 36 external controls were included. The lower sums retain levels through \(2m=156\), with first omitted level 158. The largest ordinary energy thresholds for \(N,T,A\) are \(158,102,103\). In particular the scalar omission is past every threshold. The exceptional light state uses the separate bound of Section~\ref{cover}.
\begin{center}
\begin{tabular}{llrr}
\toprule Sector & Physical dimension & Panels & Retained pairs \(m\)\\\midrule
\(N\) & \([F_*,1]\) & 1 & 78\\
\(N\) & \([1,A_*]\) & 1 & 78\\
\(N\) & \([h_*,29]\) & 25 & 78\\
\(T\) & \([G_*,33]\) & 18 & 78\\\bottomrule
\end{tabular}
\end{center}
The upper switches follow from \(B_0\) in Section~\ref{tails}. Only the scalar support changed. The same integer vector on the identical \(p\) interval has the same angular thresholds and unchanged spinning domains, so the 179 original spinning tests still apply. Floor and Deep already include the enlarged scalar sets on their entire intervals. Open19 applies down to \(1.23610\) in \(T\) and forces neutral mass in \((1.0025,H_*)\subset(F_*,h_*)\). The seven-stratum join gives the two conclusions by the argument of Section~\ref{cover}.
\end{proof}
Under the single-dimension hypothesis and the separate assumptions in Section~\ref{thermal},
\[
 s>\frac{75516001}{50000000},\qquad
 \nu_{\rm crit}>\frac{50000000}{74483999},\qquad
 \alpha<-\frac{1032002}{74483999}.
\]
The original closed shuttle slot is contained in \([F_*,A_*]\). The existence argument permits any number of degenerate operators at the forced dimension.
\newpage
\sect{A charged moment in place of a gap}\label{addendum}
The charged hypothesis of Theorem~\ref{new} can be replaced by information about a weighted average. The comparison point in the next result is \(G=1.23618\). It differs both from the hard floor \(G_*\) and from \(B=1.23613\) in the proof of Theorem~\ref{means}. Write
\[
 {\cal M}_{\xi}(u)=\int_{(1/2,u]}(d-G)\,\dd\xi(d).
\]
An atom at the upper endpoint is counted. Empty charged support there gives integral zero and satisfies the weak inequality. No division by a possibly vanishing mass is required.

\begin{theorem}[Signed charged moments]\label{comparison}
Adopt the common assumptions of Section~\ref{main}. Choose any one row of the following table. In that row assume \(p\) belongs to the indicated closed interval and \({\cal M}_{\xi}(u)\ge0\). There is no additional charged scalar gap.
\begin{center}
\begin{tabular}{lll}
\toprule
Doublet dimension & Measure \(\xi\) & Cutoff \(u\)\\\midrule
\([1/2,P]\)& ordinary squared coefficients \(\mu_T\)& \(7/4\)\\
\([P_-,P]\)& ordinary squared coefficients \(\mu_T\)& \(5/2\)\\
\([P_-,P]\)& central block weights \(\nu_T\)& \(11/4\)\\\bottomrule
\end{tabular}
\end{center}
If \(\N([1/2,F_*))=0\), then \(\N((A_*,h_*))>0\). Alternatively, if at most one neutral scalar dimension contributes below \(h_*\), it exists and satisfies \(A_*<s<H_*\).
\end{theorem}

Thus each row excludes neutral support in \(\slot\), including both endpoints and the empty case below three. A charged atom below \(G\) may be compensated by weight above it within the specified interval. Conversely a hard floor at \(G_*\) alone does not guarantee a nonnegative moment about \(G\).

\begin{proof}
For each of the two neutral tests in Theorem~\ref{new} keep its entire functional, including the identity. The external interval, all spinning domains and the neutral scalar set are unchanged. It suffices to prove nonnegative total action on the charged scalars. At each external Bernstein control \(i\), write \(V_i(d)\) for the charged scalar action with its physical normalization restored. Put \(q_0=4r_0\). The two types of lower comparison on \(1/2<d\le u\) are
\begin{align*}
 V_i(d)&\ge \sigma_i q_0^G(d-G) &&\text{for the ordinary test},\\
 V_i(d)&\ge \sigma_i(d-G)g_{d,0}(1/2,1/2) &&\text{for the central test}.
\end{align*}
Here \(\sigma_i>0\) may depend on the control, vector and test. Within each comparison the same slope must work on both sides of \(G\). Above \(u\) the original ray sign applies because every chosen vector already covers the ray from \(G\).

\newpage
The computation follows Section~\ref{prices} with the new comparison point. For all vectors the deficit panels have knots \(1/2,1,1.2,1.23,1.236,G\). The surplus calculation covers 15 adjacent panels from \(G\) to three. The table gives sufficient endpoints for each individual comparison before taking a common cutoff. Here \(C\) is the largest charged state threshold and \(2m\) the last retained level. A dash means that the central comparison is unused.
\begin{center}
\small
\begin{tabular}{lrrrrrr}
\toprule
Vector & Controls & \(C\) & \(m\) & Ordinary \(f=1\) & Corrected & Central\\\midrule
Floor & 22 & 48 & 36 & \(5/2\)& \(5/2\)& ---\\
Deep & 26 & 44 & 38 & \(13/8\)& \(7/4\)& ---\\
Open19 &20&30&36& \(11/4\)& \(11/4\)& \(3\)\\
Reach (focus)&36&102&51& \(9/4\)& \(5/2\)& \(11/4\)\\\bottomrule
\end{tabular}
\end{center}
The first omitted energy is at least \(1/2+2m+2\), exceeding \(C\) in every row. The charged-sector calculation uses its own \(C\), even if a neutral threshold is larger. The unchanged spin tests retain their original truncations. The light top state is paid separately as in Section~\ref{cover}. The central comparison uses the lower retained diagonal sum below \(G\) and the upper enclosure above \(G\), with the relative error bounded by \(2^{-80}\) as in Section~\ref{prices}.

For the ordinary comparison two final panels use fractions below one. On \([13/8,7/4]\) for Deep and \([9/4,5/2]\) for Reach, respectively, they are
\[
 f_D=\frac{1128449497645524665}{1152921504606846976},\qquad
 f_R=\frac{553889697758469619}{576460752303423488}.
\]
Put \(x=d-G\). At both ends of each panel the rational exponential estimate of Section~\ref{prices} gives
\[
 f(1+3x/5)q_0^x-1 >
 \begin{cases}0.042 &\text{for Deep},\\0.047 &\text{for Reach}.\end{cases}
\]
Log concavity of the positive product extends the comparison across each panel. These are margins in the conversion of weights. They do not estimate the distance of crossing data from the excluded region.

For the full interval the mass test uses Floor, Deep and Reach in order, and the existence test uses Open19. The last strip alone needs only Reach and Open19. The ordinary Floor, Deep and Open19 inputs agree exactly with their earlier certificate. The new calculations use the Focus vector Reach and recompute both central comparisons. The full cover has seven strata, counting singleton seams. The last strip has three. In each case integration of the appropriate lower bound and the nonnegative Bernstein combination give nonnegative charged action. Strict identity positivity then excludes the same two neutral supports as before.
\end{proof}
\newpage
\sect{A limit of the finite projection}\label{arc}
\begin{proposition}[Additional near-short neutral scalar]\label{obstruction}
Take \(p=P\) and retain all \(i+2h\le37\) in the three rows of Section~\ref{normal}. For every
\[
                        \tfrac12<d\le\frac{819313143}{1638400000}
\]
there is a positive primary measure solving these 570 coordinates with unit identity. Its scalar sites below three are precisely \(G\) in \(T\) and \(U,d\) in \(N\), with strictly positive weights. Its spinning primaries are long.
\end{proposition}
This excludes separation by any linear combination of these coordinates for this \emph{enlarged} support, even with a different functional for each \(d\). The extra scalar violates the neutral assumptions of I--III. No crossing equations beyond the projection, full CFT realization or optimality of the endpoint are asserted.

\begin{proof}
There are \(\sum_{h=0}^{18}3(19-h)=570\) coordinates. The \code{arc} certificate encloses a square matrix \(C\) of primary columns divided by \((4r_0)^d\), with reference neutral sites \(0.5000001,0.5001\) at indices \(i,j\). Each fixed column uses 136 level pairs and Eq.~\eqref{absolute}. Choose positive dyadic weights \(u\), put \(T_0=C\,\mathrm{diag}(u)\), and let \(b\) be the negative identity column. For a dyadic approximate inverse \(X_0\), certify
\[
 h_0\ge\|\mathrm{Id}-X_0T_0\|_\infty,\quad
 e\ge\|X_0(b-T_0\mathbf1)\|_\infty,\quad h_0+2^ke<1 .
\]
The Neumann series gives \(\|B'-\mathbf1\|_\infty<2^{-k}\) for \(B'=T_0^{-1}b\), with \(k=433\). Thus the normalized coefficients \(u_i B'_i\) are positive. The physical weights divide these by \((4r_0)^{d_i}\). For every additional column \(Y\), enclose \(T_0^{-1}Y\) about \(Z=X_0Y\) with radius \(h_0\|Z\|_\infty/(1-h_0)\).

For the new scalar remove its positive radial normalization and clear the pole by a positive factor for \(d>1/2\). The moving column uses 128 level pairs with a uniform omitted allowance. On writing \(d=1/2+wu\) for interval width \(w\), convert powers through degree twelve to 13 Bernstein controls. Add the sum of absolute higher coefficients to every radius together with the tail and inverse errors. This includes the limiting control at zero without coupling an exactly short scalar.

For each transformed control \(V\), choose a certified inverse image \(F\) of a positive aggregate of high columns. Solve on the removed indices for \(\lambda B'=V+\eta F\). With \(D'=B'_i F_j-B'_j F_i\),
\[
 \lambda=(V_i F_j-V_j F_i)/D',\qquad
 \eta=(V_i B'_j-V_j B'_i)/D'.
\]
Check strict sign of \(D'\), \(\lambda>0,\ \eta\ge0\) and
\(\lambda B'_k-V_k-\eta F_k>0\) for every other index. If the numerator of \(\eta\) has ambiguous sign, the checker certifies both branches using appropriate aggregates. The true sign selects a branch. Taking the Bernstein combination expresses a positive multiple of \(-I\) in the new columns. Undo their positive scalings and normalize by this multiple. The two reference sites have disappeared. This construction uses actual primary columns with a two-sided tail bound. An omission justified by positivity alone would not suffice for feasibility.
\end{proof}
\newpage
\sect{Verification and reproducibility}\label{replay}
The computational companion contains integer witnesses, exact domains, arithmetic programs and reference reports. Its five base archives come from revision \code{a3f9cf3}. Two subsequent calculations verify the enlarged neutral support and the charged comparisons. The following map specifies what must be checked for each result.
\begin{center}
\small
\begin{tabular}{ll}
\toprule
Statement & Required calculations\\\midrule
Theorem~\ref{wide} & \code{outlook}\\
Theorem~\ref{focus} & \code{focus}\\
Theorem~\ref{means} & \code{balance}, \code{outlook}, \code{plain} and their joins\\
Theorem~\ref{new} & \code{focus}, \code{extend} and the enlarged cover\\
Theorem~\ref{comparison} & Theorem~\ref{new}, \code{outlook}, \code{plain}, \code{prices} and the moment checks\\
Proposition~\ref{obstruction} & \code{arc}\\\bottomrule
\end{tabular}
\end{center}
In a clean extraction use CPython 3.10 or later with assertions enabled and \code{python-flint==0.9.0}. From the archive root the complete serial command is
\begin{verbatim}
python -I -B -u replay.py all
\end{verbatim}
The \code{recorded} mode checks file digests, report structure, coverage, selected rational comparisons and negative controls. It takes the saved block signs as premises. The \code{prices} mode regenerates the new charged comparisons and \code{extend} the enlarged scalar calculation. Both rely on earlier reports. Only \code{all} regenerates all five base calculations and both extensions and checks the joins.

\paragraph{Verifier boundary.}
The reader compares fresh base reports in full with canonical references. It pins the exact bytes parsed for both extensions independently of the manifest and requires byte equality on regeneration. It also recomputes the Weaker identity up to scale, identity-to-slope bounds and cutoff comparisons. Agreement with a reference establishes neither its mathematical validity nor a fresh execution. The latter requires an observed run from clean inputs.

\paragraph{Trust assumptions.}
The analytic identification of the crossing rows, physical blocks, convergence and null states, and the proofs of the remainder estimates require mathematical review. Arithmetic relies on the source programs, Python integer and rational operations, FLINT polynomial arithmetic and Arb enclosures for the projection. Integer signs and directed bounds decide the exclusion tests. There is no proof-assistant kernel.

\paragraph{Prior methods.}
Reehorst~\cite{reehorst} develops certified positivity and region bounds for the Ising problem. The present proof combines a continuous high-energy cone, discrete angular momenta below its switch and an explicit allowance for the highest-spin light scalar descendants. SPLP~\cite{splp} and \code{scalar\_blocks}~\cite{blocks} are useful for exploration. The verifier needs neither a numerical optimizer nor an external block table.
\newpage
\sect{Scope of the conclusions}
The bounds use only one four-point function. In particular, the assumptions concern the support observed by that function. Additional neutral operators can escape these tests if they have zero coupling to the doublet. Positive weight inside the forced interval identifies a thermal scalar only under the separate identification in Section~\ref{thermal}.

For a fixed measure in Theorem~\ref{comparison} and \(G\le u\le v\),
\[
 {\cal M}_{\xi}(v)-{\cal M}_{\xi}(u)=\int_{(u,v]}(d-G)\,\dd\xi(d)\ge0.
\]
Thus the shorter cutoff hypothesis implies the longer one. The converse can fail when mass above \(u\) offsets a deficit below \(G\). Proving exclusion under the weaker, longer cutoff hypothesis requires verifying the surplus inequalities on the added interval. Changing the measure also requires a separate comparison.

Proposition~\ref{obstruction} concerns a larger neutral support and finitely many derivatives. It gives no positive solution to the full crossing problem.

\paragraph{Computational provenance.}
The research and manuscript were developed with substantial AI assistance, including generation of mathematical arguments, implementation of the certificate programs, drafting and computational review. The numerical search proposed candidate vectors. The accompanying verification programs check their action independently of the search procedure. The paper and the source of the verification programs are intended to be read together.

\end{document}